\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Row symmetry and transversal extensions of Latin squares with small imbalance},pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}
\newcommand{\ind}{\mathbf 1}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\ov}{\overline}
\begin{document}
\title[Row symmetry and transversal extensions]{Row symmetry and transversal extensions of Latin squares with small imbalance}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\begin{abstract}
For two rows of a Latin square, sum the absolute differences
of the positions of corresponding symbols. Xia, Gomes, Selman
and Szeider proved that the total absolute deviation of these
distances from their mean is at least $4N(N-1)/9$ for orders
$N\equiv1\pmod3$. We prove that equality forces a sharp loss of
symmetry. After any one symbol is omitted, at most four rows
can have a transitive distance matrix. We give a stability
estimate allowing several omissions and changes of positions.
In particular, extending a position table with transitive row
distances along one transversal costs at least
$(1/32-o(1))N^3$ in total deviation. For group tables we
exclude equality at every eligible order $N>1$, for every
ordering of the ranks and every insertion position. At order
$88$ the lower bound for this class is $8800$. Unrestricted
attainment at order $88$ remains open.
\end{abstract}
\maketitle

\section{Introduction}
For a Latin square of order $N$, write $Q(i,c)$ for the position
of symbol $c$ in row $i$, numbered from zero. The position table
$Q$ is Latin. Indeed, the positions in one row are distinct,
and two occurrences of a fixed symbol cannot share a position.
Conversely, inverting each row of a Latin position table gives
a Latin square by the same argument.
For any real array $P$ put
\[
 D_P(i,j)=\sum_c |P(i,c)-P(j,c)|.
\]
We use ordinary distance throughout. Put
\[
  \mu_N=N(N+1)/3,\qquad
  I(Q)=\sum_{i<j}|D_Q(i,j)-\mu_N|.
\]
A symmetric matrix on a finite index set is \emph{transitive}
if the permutations preserving its entries act transitively on the
indices. A set of rows is transitive for $P$ if the restriction
of $D_P$ to those rows is transitive. The permutations need only
preserve this restricted matrix.

For $N=3k+1$, Xia, Gomes, Selman and Szeider
\cite[Theorems 3 and 6]{Xia} proved
\begin{equation}\label{e:target}
               I(Q)\ge 4N(N-1)/9
\end{equation}
and found examples of equality for eligible orders from $4$
through $52$. We call equality \emph{attainment}. The data of
Trlstanc and contributors \cite{Trl}, retiredrats \cite{RR}
and \cite{AH} give attainment at every eligible order
through $85$ and also at $97$. This leaves $88$ as the first
gap in the certificates. We ask what symmetry can survive if
one tries to construct an attaining square from a smaller one.

\subsection{Results}
First suppose we know all positions except those of a few
symbols. The next theorem applies even if the selected rows
have no symmetry on the full position table.

\begin{theorem}\label{t:one}
Let $Q$ attain \eqref{e:target}. Delete any $s\ge1$ symbol
columns of $Q$, retaining the numerical values in the other
columns. Every transitive set of rows in the resulting array
has size at most $7\cdot 2^{2^{s-1}}$. For $s=1$ the sharp
bound is four, attained at $N=7$.
\end{theorem}

The statement concerns symmetry \emph{after} the deletion.
The original distance matrix may itself be transitive. We also
allow changes to the positions.

\begin{theorem}\label{t:edits}
Take any Latin position table $Q$ of order $N$. Restrict to $m$
rows and omit $s\ge1$ symbol columns. Change some of the remaining
entries to obtain an integer array $P$ with entries in $[0,N-1]$.
Write $M$ for the maximum, over these rows, of the sum of
absolute changes in that row. Write $B$ for the maximum, over
remaining columns and thresholds $t$, of the number of entries
whose indicator of being less than $t$ has changed in that column.
Use zero for empty maxima. If $D_P$ is transitive, then
\[
 m\ll_s 1+ I(Q)^{1/3} + N^{1/2}(BM)^{1/4}.
\]
For $s=1$, $m=N-1$, and $BM=o(N^2)$, one has
\begin{equation}\label{e:median}
                  I(Q)\ge(1/32-o(1))N^3.
\end{equation}
\end{theorem}

In particular, consider the usual prolongation along a transversal
\cite[Construction 1]{Sh}. In a Latin position table of order
$n$ select a set of $n$ cells meeting each row, column and rank
once. Insert a new rank at any position, keeping the old ranks
in order. Move each selected entry to the new column of its
row and to the new row of its column. Put the new rank in all
selected cells and in the new corner. This gives a Latin table
of order $N=n+1$. We apply this operation to position tables.

We can compare the old part with the starting table at its
original ranks. Each old row then has total movement at most
$2N$. Each old column has at most two changes at any threshold,
one from shifting the ranks and one from the transversal.
Thus \eqref{e:median} holds whenever the starting distances are
transitive, with no hypothesis on the starting imbalance.
More generally, for a fixed number $s$ of disjoint transversals
with the usual Latin completion in the new corner, the same
comparison gives $M\le2sN$, $B\le2s$. Transitive starting
distances again force imbalance of order at least $N^3$ by
Theorem~\ref{t:edits}.

For one transversal, Trlstanc \cite{Trl} proved a cubic lower
bound for insertion at the end from a perfectly balanced
table. The estimates in \cite{AH} include a lower bound
$(3625/31104-o(1))n^3$ on the \emph{sum} of the two
imbalances for arbitrary insertion. Theorem~\ref{t:edits}
allows a starting imbalance that already exceeds this sum bound.
For a group table we can exclude even the small orders.

\begin{theorem}\label{t:group}
Let $n$ be any positive multiple of three and let $G$ be any
group of order $n$. Order the elements of $G$ arbitrarily to
make its multiplication table a table of ranks. No prolongation
along one transversal attains \eqref{e:target} at $N=n+1$.
If $N=88$, every such prolongation satisfies $I(Q)\ge8800$.
\end{theorem}

The group may be nonabelian. Permuting the rows and the symbol
columns before choosing the transversal has no effect on the
conclusion. The order-$88$ target is $10208/3$.
The exclusion concerns the extension operation. There is no
general requirement that a Latin square admit such a representation.

\subsection{Plan of the proofs}
Deleting a symbol subtracts the distance matrix of points on
a line. At equality the original off-diagonal distances vary
by only two. An automorphism of the remaining distances must
therefore preserve the geometry of the omitted ranks up to
a bounded additive error. Section~\ref{s:deletion} uses this
observation on triples of rows and then on averages over three
sets. For one deletion, Section~\ref{s:median} compares the
sorted rows of a centered distance matrix with an invariant
matrix. A different argument in Section~\ref{s:extension}
sums the change along group shifts. The resulting restrictions
on two rectangles of the table also give a quantitative estimate
at order $88$ in Section~\ref{s:88}. Section~\ref{s:certificates}
records the finite examples and the limitations of local repairs.

\subsection{The two distances}
We recall the equality test, including its converse
\cite{RR,AH}. For a fixed row, summing over the other rows in
one symbol column runs through all other ranks. Then summing
over symbols runs through all choices of the first rank. The
row sum of $D_Q$ is therefore
$\sum_{u,v=0}^{N-1}|u-v|=2\sum_{j=1}^{N-1}j(N-j)=(N-1)\mu_N$. Each distance is even,
since the signed differences sum to zero. Put
\[
   a=3k(k+1)=(N(N+1)-2)/3,\qquad
   z_{ij}=(D_Q(i,j)-a)/2\quad (i\ne j).
\]
Then $\sum_{j\ne i}z_{ij}=k$. With $x_+=\max(x,0)$, set
\[
 X=\sum_{i<j}(z_{ij}-1)_+,\qquad Y=2\sum_{i<j}(-z_{ij})_+.
\]
The identity
$|2z-2/3|=2/3+2z/3+(4/3)((z-1)_++2(-z)_+)$ for integral $z$
gives
\begin{equation}\label{e:excess}
       9I(Q)=4N(N-1)+12(X+Y).
\end{equation}
Attainment is equivalent to $D_Q(i,j)\in\{a,a+2\}$ for
every distinct pair. Each row then has exactly $k$ partners at
the larger distance. At $N=1$ the condition is empty and
$I(Q)=0$.

\subsection{Relation to approximation results}
One can prescribe either endpoint on all but
$O(N(\log N)^C)$ unordered pairs at large eligible orders
\cite[Theorem~1.1]{Near}. The exceptional pairs can have large
errors. In another direction, under the Riemann hypothesis for
Dirichlet $L$-functions, a square at every order can have maximum
absolute error $O(N(\log(2N))^C)$ \cite[Theorem~1.1]{Max}.
A separate construction under the same hypothesis gives
$I=O(N^{5/2}(\log(2N))^C)$ and maximum error
$O(N^{3/2}(\log(2N))^C)$ simultaneously
\cite[Theorem~1.1]{Joint}. The constant $C$ may vary. Exact
attainment requires maximum error at most $4/3$, by evenness.
None of our proofs below uses a hypothesis on zeros of $L$-functions.

\section{Symmetry after deletion}\label{s:deletion}

Write $T(i,j)=\sum_{c\text{ omitted}}|Q(i,c)-Q(j,c)|$ on
the chosen rows. We use a simple consequence of the monotone
subsequence theorem of Erd\H os and Szekeres \cite{ES}.
For points with distinct values in each of $s$ coordinates,
more than $r_s=2^{2^{s-1}}$ points guarantee three of them
with the second between the other two in every coordinate.
Indeed, order by the first coordinate and successively extract
monotone subsequences in the others. A list of more than
$l^2$ distinct numbers has such a subsequence of length
$l+1$, since otherwise the lengths of the longest increasing
and decreasing subsequences ending at each term give distinct
pairs in $\{1,\ldots,l\}^2$.

\begin{proof}[Proof of Theorem~\ref{t:one}]
Let the chosen row set have size $m$. We may take $m\ge2$.
If $g$ preserves the
remaining distances, then
\[
                |T(gi,gj)-T(i,j)|\le2.
\]
For each row $j$, choose such a permutation $g_j$ sending
$j$ to the row of smallest rank among the chosen rows in
the first omitted column.
Mark the at most three other rows that $g_j$ sends to within
three places of this minimum. If $j$ lies coordinatewise between
$i$ and $l$, then $T(i,j)+T(j,l)-T(i,l)=0$. After $g_j$ the
left side is at most six. Its first coordinate alone contributes
at least eight unless $i$ or $l$ was marked by $j$.

Join each row to the rows it marked. Every induced subgraph has
average degree at most six, so successive removal of a vertex
of degree at most six gives a seven-coloring in reverse order.
Each color class has size at most $r_s$ by the preceding
monotone subsequence argument.

For $s=1$ write $x_i$ for the omitted rank and
$H=\max x_i-\min x_i$. Subtract the smallest rank so that
the endpoints are $0,H$. Consider the score
\[
        d(i,j)=|x_i-x_j|-2z_{ij}\quad(i\ne j),\qquad d(i,i)=0.
\]
Off the diagonal this is $a$ minus the remaining distance, so
it is transitive. Each point has a partner of score at least
$H-2$, since the endpoints have such a score and the action
is transitive. This confines the ranks to
$\{0,1,2,H-2,H-1,H\}$. If $H>4$ the ranks $2,H-2$ cannot
both occur. Indeed, rank $2$ has only one possible partner of
score at least $H-2$, namely $H$. Rank $H-2$ must then have
such a partner at $0$. But $0$ also has $H$, contrary to
transitivity. Hence $m\le5$, also when $H\le4$.

If all ranks have the same parity, at most four of the six
listed places are possible. Otherwise an automorphism taking
one rank to another of opposite parity interchanges the two
parity classes, since $d(i,j)\equiv x_i-x_j\pmod2$. Now $m$
is even, again giving $m\le4$.

For sharpness use the order-seven permutation of \cite{Trl}
in the convention of \cite{AH}. Put $Q(i,c)=p(i+c\bmod 7)$,
where $p=(3,1,0,5,2,4,6)$. The three distances at shifts $1,2,3$
are obtained by direct summation and lie in $\{18,20\}$.
After removing $c=0$, the distances on rows $0,3,4,6$ are
\[
 \begin{pmatrix}
 0&16&17&15\\16&0&15&17\\17&15&0&16\\15&17&16&0
 \end{pmatrix}.
\]
The three double transpositions preserve this matrix.
\end{proof}

\subsection{An estimate for changes of positions}
All implied constants below are absolute unless a dependence
is indicated. The following comparison uses the cut identity
as in \cite{AH}. Denote the array on the retained rows and
columns before editing by $Q_0$. When needed, a vector on these
rows is extended by zero to the other rows. Put $I=I(Q)$.

\begin{lemma}\label{l:edit}
Suppose $BM\le N^2$. If $u,v$ have sum zero, absolute sum at
most two and maximum absolute entry at most $1/r$, then
\[
 \big|u\tr (D_{Q_0}-D_P)v\big|
            \ll \frac{N\sqrt{BM}}r+\frac I{r^2}.
\]
\end{lemma}
\begin{proof}
For an array $A$ let $U_A$ have columns
$(\ind_{\{A(i,c)<t\}})_i$ indexed by $c$ and $1\le t<N$.
Counting separating cuts gives
\[
                 u\tr D_A v=-2\langle U_A\tr u,U_A\tr v\rangle.
\]
In particular
\[
 \norm{U_{Q_0}\tr u}_2^2\le\norm{U_Q\tr u}_2^2
           \le \mu_N/r+I/r^2
\]
by comparison with the matrix having constant off-diagonal
entries $\mu_N$ and diagonal zero.
For $Z=U_{Q_0}-U_P$ we have
$\norm{Z\tr u}_\infty\le B/r$ and $\norm{Z\tr u}_1\le2M$.
Thus $\norm{Z\tr u}_2^2\le2BM/r$.
Use the same estimates for $v$ and expand the two inner products.
The mixed term involving $\sqrt{I}$ is bounded by a constant
times $I/r^2+BM/r$, and $BM\le N\sqrt{BM}$.
\end{proof}

\subsection{Large sets in monotone order}
For fixed $s$, in any sufficiently large collection of $m$
points as above there are three disjoint sets $A,B_0,C$, each
of size $\gg_s m$, such that every point of $B_0$ lies between
every choice of a point of $A$ and a point of $C$ in all
coordinates. To see this, divide the order in each coordinate
into $l$ consecutive parts of almost equal size, for a fixed
$l>4s(r_s+1)$. Discard boxes containing fewer than $m/(2l^s)$
points. At least $m/2$ points remain. Choose $r_s+1$ occupied
boxes with distinct parts in every coordinate, discarding at
most $s\lceil m/l\rceil$ points at each choice. Apply the
three-point assertion to the tuples of part indices.

\begin{proof}[Proof of the first estimate in Theorem~\ref{t:edits}]
It suffices to consider large $m$ and $BM\le N^2$. If $BM>N^2$,
the term $N^{1/2}(BM)^{1/4}$ already exceeds $N$.
Take $A,B_0,C$ as just constructed from the omitted ranks.
Fix a sufficiently small $\eta>0$ depending only on $s$, with
$4\eta m<\min(|A|,|C|)$. For a uniform automorphism of $D_P$
each row has uniform image. Hence some $g$ maps $\gg_s m$
members of $B_0$ into the first $\lfloor\eta m\rfloor$ places
in the order of the first omitted coordinate. Keep just those
members. Remove from $A,C$ the rows sent into the first
$\lfloor2\eta m\rfloor$ places. Use the three-set assertion
on the \emph{images} of the retained middle set. We obtain
subsets $D,E,F$ of that set, of sizes $\gg_s m$, such that
$gE$ lies coordinatewise between $gD$ and $gF$.

For a symmetric matrix $K$ let $K(A,B_0)$ denote its average
on $A\times B_0$ and put
\[
 \begin{aligned}
 \Delta_K(A,E,C)&=K(A,E)+K(E,C)-K(A,C),\\
 \Phi_K&=\Delta_K(A,E,C)-\Delta_K(D,E,F).
\end{aligned}
\]
Write $\Phi_K^g$ for the same expression on the images.
For $T$ the first triangle excess is zero and the second is
nonnegative. After applying $g$ the second is zero and the
first is $\gg_s m$ by the first coordinate, where the ranks
are distinct integers. Thus
\begin{equation}\label{e:triangle}
                         \Phi_T^g-\Phi_T\gg_s m .
\end{equation}
The same middle set in the two triangles is important.
Writing $u_A$ for the uniform probability vector of a set, we have
\[
 \Delta_K(A,E,C)=(u_A-u_E)\tr K(u_E-u_C)+K(E,E).
\]
Consequently Lemma~\ref{l:edit} applies to $\Phi$ and its
translate with $r\gg_s m$. Also $|\Phi_{D_Q}|+|\Phi_{D_Q}^g|
\ll_s I/m^2$ by disjointness and cancellation of the constant
off-diagonal matrix. Since $T=D_Q-D_{Q_0}$ on the chosen rows
and $\Phi_{D_P}^g=\Phi_{D_P}$, \eqref{e:triangle} gives
\[
                     m\ll_s I/m^2 + N\sqrt{BM}/m .
\]
Bounding the right side by twice its larger term gives
the asserted estimate.
\end{proof}

\section{A cubic lower bound for one missing symbol}\label{s:median}

We prove \eqref{e:median}. Set $m=N-1$, and work along any
sequence with $I=O(N^3)$ and $BM=o(N^2)$. This suffices by
taking a subsequence if necessary. For the omitted symbol let
$x_i$ be its rank in row $i$ divided by $N$. These numbers are
the grid $0,1/N,\ldots,(N-1)/N$ with one point omitted.
Define
\[
 \kappa(x,y)=\min(x,y)^2+(1-\max(x,y))^2-1/3,\qquad
 K_{ij}=\kappa(x_i,x_j).
\]
The kernel is the negative of the centered distance on
$[0,1]$. Indeed $\int_0^1|x-y|\,dy=x^2-x+1/2$ and the
double integral is $1/3$.

Write $H_d$ for the orthogonal projection off the constants in
dimension $d$, and $A_d$ for the matrix of ones off the diagonal
and zeros on it. All matrices on the retained rows are of size
$m$. Use the normalized sum
$\langle L,W\rangle_m=m^{-2}\sum_{i,j}L_{ij}W_{ij}$.

\begin{lemma}\label{l:weak}
On the retained rows put
\[
 R=(D_Q-\mu_N A_m)/N,\qquad
 B_0=H_m(D_P-\mu_N A_m)H_m/N .
\]
Then $B_0$ is invariant under a transitive permutation group
$\Gamma$ and, uniformly over all subsets $U,V$ of the rows,
\[
                 \langle R-B_0+K,\ind_{U\times V}\rangle_m=o(1).
\]
\end{lemma}
\begin{proof}
Use the group of $D_P$. Since $D_Q=D_{Q_0}+T$ on the retained
rows, it suffices first to compare the centered matrices.
Apply the proof of Lemma~\ref{l:edit} with
$u=H_m\ind_U/m$ and $v=H_m\ind_V/m$. Before the final
inequality there, the two squared norms for the original cuts
are $O(N)$, and those for the change are $o(N)$. Thus the
error after division by $N$ is $o(1)$. Also $H_m T H_m/N$
is $-K+O(1/N)$ entrywise by the grid formula for the row
means of $|x_i-x_j|$.

We can now remove centering. On the full table put
$L=-H_N D_Q H_N$. By the cut identity $L$ is positive
semidefinite. The row sums of $D_Q$ give constant diagonal
$\mu_N(1-1/N)$ for $L$. Put $E=D_Q-\mu_N A_N$, so
$E=\mu_N H_N-L$. Since the largest entry of $E$ in absolute
value is $O(N^2)$ and the sum of absolute values is $2I$, its
Frobenius norm is $O(N^{5/2})$. The operator norm of $L$ is
therefore $O(N^{5/2})$. In any row $i$ of $L$ the squared
Euclidean norm is $(L^2)_{ii}\le \norm{L} L_{ii}=O(N^{9/2})$.
Thus the omitted row of $E$ has sum of absolute values
$O(N^{11/4})$. As $E$ has zero row sums, the absolute sum of
the row sums of $R$ is $O(N^{7/4})$. Centering $R$ changes
the normalized tests by $o(1)$, as required.
\end{proof}

\begin{lemma}\label{l:median}
Under the hypotheses of Lemma~\ref{l:weak}, there is a symmetric
matrix $Z$ invariant under $\Gamma$ such that
\[
 \frac1{m^2}\sum_{i,j}|R_{ij}|
             \ge \frac1{m^2}\sum_{i,j}|K_{ij}-Z_{ij}|-o(1).
\]
\end{lemma}
\begin{proof}
For each pair $i,j$ take $Z_{ij}$ to be the lower median
of $K_{gi,gj}$ over $g\in\Gamma$. Fix an even integer $l$.
Take $l$ independent uniform elements $g_1,\ldots,g_l$ of
$\Gamma$. For each pair order the $l$ numbers
$K_{g_h i,g_h j}$ after replacing each argument of $\kappa$
by the midpoint of its interval in a partition of $[0,1]$
into $d$ equal intervals. Break ties by the index $h$.
Use coefficients $\alpha_h(i,j)$ equal to $1$ for the
larger half and $-1$ for the smaller half.

For fixed $l,d$, each coefficient is constant on at most
$d^{2l}$ rectangles. The same holds after pulling back by
$g_h^{-1}$. Thus Lemma~\ref{l:weak} applies uniformly to these
tests. In fact the row index is partitioned by the $l$ interval
labels of its images, and the column index by the same rule.
Since $B_0$ is invariant and $\sum_h\alpha_h(i,j)=0$,
the $B_0$ terms cancel pointwise in the sum over $h$.
Consequently
\[
\begin{aligned}
 \frac1{m^2}\sum_{i,j}|R_{ij}|
 &\ge -\frac1{lm^2}\sum_{h,i,j}\alpha_h(i,j)R_{g_h i,g_h j}\\
 &\ge \frac1{m^2}\sum_{i,j}\min_{v\in\R}
               \frac1l\sum_h |K_{g_h i,g_h j}-v|-O(1/d)-o(1).
\end{aligned}
\]
Here the signed sum for the rounded numbers is their absolute
deviation from a median. Both that sum and the minimum change
by $O(1/d)$ after normalization, since $\kappa$ is Lipschitz.

For any probability distribution on an interval of length one
with cumulative distribution function $F$, the minimum mean
absolute deviation from a constant equals
$\int\min(F(t),1-F(t))\,dt$. This follows by splitting the
integral at a median. At each $t$ the empirical cumulative
distribution from $l$ samples has expected absolute error at
most $1/(2\sqrt l)$ by its variance. The range of $\kappa$
has length one, so after expectation the loss from sampling
is at most $1/(2\sqrt l)$. Let $N$ tend to infinity at fixed
$l,d$, then take $l,d$ arbitrarily large.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{t:edits}]
For a matrix $K$ sort each row in increasing order, writing
$K_{i,(j)}$ for its $j$th entry in this order. All the sorted
rows of $Z$ are the same. Sorting two lists together can only
decrease the sum of absolute differences, as seen by exchanging
an inverted pair. It follows that
\[
 \frac{I}{Nm^2}\ge
 \frac1{2m^2}\sum_j\min_{v\in\R}\sum_i|K_{i,(j)}-v|-o(1).
\]
Denote the expression before the error term by $\gamma(K)$.

For a fixed even $d$ take the midpoint grid of size $d$ in place
of the $x_i$, obtaining $K^{(d)}$. Then
\begin{equation}\label{e:midpoint}
           \gamma(K)\ge \gamma(K^{(d)})-\frac1{2d}-O(1/N).
\end{equation}
Indeed, repeating all rows and columns the same number of
times does not change $\gamma$. Repeat the two grids to a
common size and match them in order. Their mean absolute
difference is at most $1/(4d)+O(1/N)$ by comparison with a
uniform point on $[0,1]$. The kernel is $2$-Lipschitz in
each variable. The mean entrywise error is thus at most
$1/d+O(1/N)$, also after sorting the rows. Taking the minimum
over $v$ and the factor $1/2$ proves \eqref{e:midpoint}.

For reproducibility we give the short integer computation at
$d=512$. For $0\le i<d/2$ sort the list
\[
 \big((2\min(i,j)+1)^2+(2d-2\max(i,j)-1)^2\big)_{0\le j<d}.
\]
In each column of the resulting array subtract its median and
sum absolute values. The sum over all columns is $8922566352$.
Reflection duplicates the rows and the scaling is $4d^2$,
so $\gamma(K^{(d)})=8922566352/(4d^4)$. Subtracting $1/(2d)$
leaves $540883181/17179869184>1/32$. Since $m/N\to1$,
this proves \eqref{e:median}.
\end{proof}

\section{A transversal of a group table}\label{s:extension}

Throughout this section and the next take $3\mid n$, $n\ge3$
and $N=n+1$, so $k=n/3$ and $a=n(n+3)/3$. Write the old rows
and symbol columns as elements of $G$. Choose the new rank $b$,
with $0\le b\le n/2$ by reversal. Let
\[
 f:G\longrightarrow\{0,\ldots,n\}\setminus\{b\}
\]
be an arbitrary bijection. Thus $P(i,c)=f(ic)$ already has
the gap at $b$. The transversal has cells $(i,s_i)$ where
both $i\mapsto s_i$ and $i\mapsto T_i=i s_i$ are permutations.
Write $x_i=f(T_i)$, $w_{ij}=P(j,s_i)$.
Use $\infty$ for the new row and symbol column. The extension
$Q$ agrees with $P$ except that
\[
 Q(i,s_i)=Q(\infty,\infty)=b,\qquad
 Q(i,\infty)=Q(\infty,s_i)=x_i.
\]
Introduce the overlap
\[
 C(x,y)=\tfrac12(|x-b|+|y-b|-|x-y|).
\]
It is zero for points on opposite sides of $b$ and is the
shorter distance to $b$ on the same side. Put
\[
 U_{ij}=C(x_i,w_{ij}),\qquad
 M_{ij}=U_{ij}+U_{ji}-C(x_i,x_j)\qquad(i\ne j).
\]
These numbers are integers.

\subsection{Summing over a shift}
For $h\ne1$ set
\begin{align*}
 d_h&=\sum_{u\in G}|f(u)-f(hu)|,&
 d'_h&=\sum_{i\in G}|x_i-x_{hi}|,\\
 m_h&=(a-d_h)/2,&
 \ell_h&=\sum_{i\in G}z_{i,hi}.
\end{align*}
The two distances are even by the permutation property.
Write
\[
 S=\sum_i |x_i-b|=\frac{n(n+1)}2-b(n-b),\qquad
 R_*=\lfloor n^2/4\rfloor+b.
\]
Then
\begin{equation}\label{e:rmax}
             \lceil n/2\rceil\le d'_h/2\le R_* .
\end{equation}
The lower bound uses the absence of fixed points. For the
upper bound take the differences with positive sign, whose sum
is $d'_h/2$. It is at most the sum of the largest $\lfloor n/2\rfloor$
ranks minus that of the smallest $\lfloor n/2\rfloor$ ranks in
the old list. This difference is $R_*$.

\begin{lemma}\label{l:orbit}
For $j=hi$ and $h\ne1$ one has
\begin{align}
 D_Q(i,j)&=d_h+2M_{ij},\qquad M_{ij}=m_h+z_{ij},\label{e:pair}\\
 (n-2)m_h&= S-a+d'_h/2-\ell_h .\label{e:average}
\end{align}
\end{lemma}
\begin{proof}
The old distance is $d_h$ by putting $u=ic$.
At $s_i$ the change is
$|b-w_{ij}|-|x_i-w_{ij}|=2U_{ij}-|x_i-b|$. Add the
corresponding change at $s_j$ and the new distance
$|x_i-x_j|$ at $\infty$. This proves \eqref{e:pair}.
Now $w_{i,hi}=f(hT_i)$, so
$\sum_i U_{i,hi}=S-d_h/2$. The reversed term has the
same sum, since $d_{h^{-1}}=d_h$. Also
$\sum_i C(x_i,x_{hi})=S-d'_h/2$. Hence
$n m_h+\ell_h=S-d_h+d'_h/2$, giving \eqref{e:average}.
\end{proof}

\subsection{Two rectangles}
Suppose for now that $Q$ attains. From \eqref{e:average},
\begin{equation}\label{e:integer}
 M_{ij}\le B_0=1+\left\lfloor\frac{S-a+R_*-1}{n-2}\right\rfloor .
\end{equation}
Indeed $z_{ij}=1$ implies $\ell_h\ge1$, and if $z_{ij}=0$
the extra unit in $B_0$ suffices. If $n\ge12$ and $b=0$,
then \eqref{e:rmax} and $\ell_h\le n$ give $m_h>1$
since $S-a+\lceil n/2\rceil-n>n-2$. Choose $i$ with $x_i=n$
and $j$ with $w_{ij}=1$. Here $U_{ij}=1$ and
$U_{ji}\le x_j=C(x_i,x_j)$, a contradiction.

For $b>0$ let $A$ be the $b$ old rows with $x_i<b$.
Put
\[
       L=n-b-B_0,\qquad F_0=\max(0,b-B_0).
\]
We use these parameters for $n\ge12$, where $L>0$.
For $x_i>b$ and $j\in A$ we have $M_{ij}=U_{ij}+U_{ji}$.
Consequently in the $L$ columns $s_i$ with $x_i>b+B_0$,
the rows of $A$ avoid the top $L$ ranks. These columns of
any row in $A$ also avoid the two distinct ranks $b,x_j$
already used at $s_j,\infty$. Thus
\begin{equation}\label{e:row}
                         2L<n.
\end{equation}
In the $F_0$ columns with $x_i<F_0$, the old rows outside
$A$ avoid the bottom $F_0$ ranks by the same argument.

Let $c_{u,t}$ be the number of rows of $A$ in the top $t$
ranks of symbol column $u$. Since $\sum_u c_{u,t}=bt$,
counting separated pairs as in \cite{T} gives
\begin{align}
 \mathcal V
 &=\sum_{u,t}\big(c_{u,t}-bt/N\big)^2 \notag\\
 &=\frac{b(N+1)(N-b)}6
     -\sum_{\{i,j\}\subset A}\big(D_Q(i,j)-\mu_N\big) \notag\\
 &\le\frac{b n(N+2-b)}6+Y.                        \label{e:variance}
\end{align}
Indeed, summing $c_{u,t}(b-c_{u,t})$ over columns and
$1\le t<N$ gives the sum of the distances in $A$.
For the inequality use $D_Q-\mu_N=2z_{ij}-2/3$.
This estimate holds for any $Q$, and here $Y=0$.

For $t\le L$, at least $L+1$ of the counts vanish, including
that of the new column. Cauchy--Schwarz on the remaining
columns gives a contribution at least
$b^2 t^2(L+1)/(N(N-L-1))$ at this cut. Summing and applying
\eqref{e:variance} yields
\begin{equation}\label{e:large}
       b L(L+1)^2(2L+1)\le n(n+1)(n-L)(n+3-b).
\end{equation}
For $n\ge96$ we have $b\ge n/4$ and $L\ge(n-4)/3$.
In fact \eqref{e:row} gives $b+B_0\ge(n+1)/2$ by integrality.
Combined with \eqref{e:integer} this gives
$b(b-1)\ge n^2/12-n+2$, implying the first inequality.
Also
\[
       b+B_0\le 1+\frac{5n^2/12-n/2+b(b-1)-1}{n-2}
                   \le(2n+4)/3 .
\]
Substituting the two lower bounds into \eqref{e:large}
makes the left side exceed the right side by
$30453600/81$ at $n=96$. After division by $n^4$
the substituted left side is a positive constant times
$n(1-4/n)(1-1/n)^2(2-5/n)$ and increases, while the right
side is $(1+1/n)(2/3+4/(3n))(3/4+3/n)$ and decreases.

\subsection{Finite cut calculation}
For $12\le n\le93$ the following integer refinement leaves
only $(n,b)=(12,6)$. We give the algorithm so that the small
calculation can be repeated independently.

For each $t=1,\ldots,n$ reserve the new column count
$\max(0,t+b-N)$ out of the total $bt$. Start with the $n$
remaining counts. The following rules assign some of them.
\begin{enumerate}
\item For $t\le L$ assign $L$ zeros. At $t=L+1$ those $L$
counts are at most one. If the remaining total before this
assignment is at least $n$, use $L$ ones to obtain a lower
bound on the sum of squares. Indeed any one of these counts
below one can then receive a unit from a larger count.
\item For $v=N-t\le F_0$, assign $F_0-v$ copies of $b-v$
and $v$ copies of $b-v+1$. In the indicated low columns
all $v$ bottom ranks occur in $A$, apart from the rank of
the new row when $x_i<v$. The two rules do not overlap.
\end{enumerate}
For any remaining $d$ counts summing to $dq+r$, $0\le r<d$,
use the lower bound $(d-r)q^2+r(q+1)^2$ on their sum of
squares. Add the squares of the reserved and assigned counts
and subtract $b^2t^2/N$ at each cut. Compare the sum with
\eqref{e:variance}. For the $755$ cases excluding $(12,6)$,
$28$ fail the endpoint test, $386$ fail \eqref{e:row}, and
$341$ exceed the variance bound.

\subsection{Small groups}
The remaining checks concern $n=3,6,9$ for every $b\le n/2$
and $n=12$ for $b=6$. We describe the exhaustive calculation.
For $n=3,6,9$ the groups are respectively the cyclic group,
the cyclic and symmetric groups, and the cyclic and elementary
abelian groups. At order $12$ use, in order,
\[
 C_{12},\quad C_3\times C_2^2,\quad S_3\times C_2,\quad
 C_3\rtimes C_4,\quad A_4 ,
\]
with inversion by a generator in the fourth model.
For completeness, the number of Sylow $3$-subgroups is one
or four. In the first case a Sylow $2$-subgroup complements
the normal group of order three and acts trivially or by an
inversion action. These are the first four groups. In the
second case conjugation on the four subgroups is faithful,
as the kernel lies in every normalizer of order three.
The image has index two in $S_4$, hence is $A_4$.
The latter has the model $C_2^2\rtimes C_3$ with the three
nonidentity elements of $C_2^2$ cycled.

If $f(g)$ is the smallest available rank, relabel old row
$gi$ by $i$ and use the rank function $u\mapsto f(gu)$.
Thus $f(1)$ can be fixed to the smallest available rank. The action
$(i,c)\mapsto(ig,g^{-1}c)$ preserves all products. Apply it
to put the marked cell for $1$ at $(1,1)$. Enumerate the
$(n-1)!$ remaining orders of the ranks. For each $h\ne1$
discard an order unless
\[
      \lceil n/2\rceil-n\le(n-2)(a-d_h)/2+a-S\le R_* .
\]
This follows from \eqref{e:average} and $0\le\ell_h\le n$.
For each remaining order, starting with $s_1=1$, try every
choice of $s_i$ for the next row that uses a fresh column
and a fresh product. Against every earlier row, sum the $n+1$ absolute differences
directly and require $a$ or $a+2$. Later choices cannot
change those entries.

\begin{center}
\smallskip
\begin{tabular}{crr}
\hline
$n$ & Orders passing the shift test, by model & Complete choices\\
\hline
3 & $4$ & 0\\
6 & $160,\ 24$ & 0\\
9 & $15048,\ 10368$ & 0\\
12 & $102192,\ 29280,\ 0,\ 93264,\ 2496$ & 0\\
\hline
\end{tabular}
\smallskip
\end{center}

The ancillary program \texttt{small.cpp} carries out this
enumeration. No assignment survives even on the old row
pairs. This completes the nonattainment assertion of
Theorem~\ref{t:group}.

\section{A quantitative estimate at order 88}\label{s:88}

We retain the notation of Section~\ref{s:extension} with
$n=87$, $N=88$, $k=29$ and $a=2610$. We no longer assume
attainment. By \eqref{e:excess} it suffices to contradict
\begin{equation}\label{e:assume}
                         X+Y\le4047.
\end{equation}
We first handle small $b$ by comparing two rank intervals
in the old table. For larger $b$ we allow entries in the
two forbidden rectangles and count their cost.

\subsection{Two cuts of the old table}
Let $Z_t$ denote the matrix with entries $\ind_{\{f(ic)<t\}}$
on the old rows and columns, $0\le t\le N$.
For a centered unit vector $u$ put $v_t=Z_t\tr u$.
The path starts and ends at zero. Each step has norm at most
one, being either zero or a permutation of $u$.

\begin{lemma}\label{l:spectral}
Suppose $b\le18$. Let $A_+$ and $A_-$ be the indicator
matrices for the largest $q=30$ and smallest $p=31$ old
ranks in $P$, respectively. Then
\[
 \sum_{t=1}^n\norm{v_t}_2^2
 \le C=\frac a2+\frac{a-S+(n-1)k+2\cdot4047}{n-2},\qquad
       \langle A_+\tr u,A_-\tr u\rangle\le105 .
\]
\end{lemma}
\begin{proof}
By the cut identity, the sum on the left is $-u\tr D_P u/2$.
The entries of $D_P$ off the diagonal are $a-2m_{ji^{-1}}$.
The matrix with entries $d'_{ji^{-1}}$ and diagonal zero has
nonpositive quadratic form on centered vectors. Indeed its
entries are $\sum_{g\in G}|x_{ig}-x_{jg}|$. The matrix with
entries $\ell_{ji^{-1}}$ off the diagonal and zero on it has
operator norm at most $\sum_{h\ne1}|\ell_h|$.
The sum of the $\ell_h$ is $(n-1)k$, since each full row has
sum $k$ in the $z$ variables and removing the new row and
its column subtracts $2k$ from $Nk$. Their total negative part is at most
$Y$ by counting ordered pairs. Now \eqref{e:average} gives the
claimed energy estimate.

The vectors $A_-\tr u$ and $-A_+\tr u$ occur in this order
along the path. Write $d$ for the distance between them.
If $d=0$, the inner product in the assertion is nonpositive.
Otherwise project the path onto the unit vector parallel
to their difference, with the earlier projection the greater
one.
If the projected values are $r\ge0$ and $-s\le0$, the path
contains a positive lower bound $(r-|j|)_+$ on its positive
part at integer offsets $j$ from the first index. Its
negative part has the corresponding lower bound about the
second index. The endpoints at zero ensure that all the
nonzero bounds occur within the path. For $r\ge0$,
\[
         \sum_{j\in\Z}(r-|j|)_+^2\ge 2r^3/3
\]
by the trapezoidal rule for a convex function on the positive
half-line. Thus the energy is at least
$2(r^3+s^3)/3\ge d^3/6$. When the projections have the
same sign, one has absolute value at least $d$ and the same
conclusion follows from its bound alone. Therefore
\[
 \langle A_+\tr u,A_-\tr u\rangle
    \le d^2/4\le (3C/4)^{2/3}\le105.
\]
The last inequality is $9C^2\le16\cdot105^3$ for $0\le b\le18$.
\end{proof}

\subsection{Small insertion ranks}
Let $g_h$ count the $i$ for which $x_i$ is among the largest
$q$ ranks and $w_{i,hi}$ among the smallest $p$. We have
$g_1=0$, $\sum_{h\ne1}g_h=pq$ and $g_h\le q$. Also
\[
                 (A_+A_-\tr)_{ij}=g_{ji^{-1}},
\]
since both sides count $u$ with $f(u)$ in the top $q$
and $f(ji^{-1}u)$ in the bottom $p$. On the left set $u=ic$,
and on the right use the bijection $r\mapsto T_r$.
Put $W_0=N(N^2-1)/6-S$, the sum of all pairwise distances
among the old ranks. Lemma~\ref{l:spectral} implies
\begin{equation}\label{e:weighted}
         \sum_{h\ne1}g_h d'_h/2\ge (pq-105)W_0/n .
\end{equation}
Indeed, for a cut vector $v$ of the list $(x_i)$
let $v_0=v-\ov v\one$, where $\ov v$ is its mean.
The matrix $A_+A_-\tr$ has row and column sums $pq$.
Its entries summed with weights $|v_i-v_j|/2$ give
$pq\norm{v_0}_2^2-v_0\tr A_+A_-\tr v_0$.
Sum over cuts, using $\sum\norm{v_0}_2^2=W_0/n$.

We sum $M_{i,hi}$ over the pairs counted by $g_h$.
For a fixed $i$ in the top $q$, the values $w_{i,hi}$ run
through the bottom $p$ once in this sum. The contribution
of $U_{i,hi}$ over all selected pairs is
$q(p-b)(p-b+1)/2$. For the other terms, write $j=hi$.
If $x_j<b$, an upper bound on their contribution is obtained
by summing $U_{ji}$ over \emph{all} $i\ne j$ and such $j$.
In column $s_j$ the old ranks other than $x_j$ each occur once
outside row $j$ in $P$. The bound is therefore
$\sum_{1\le d,e\le b,\ d\ne e}\min(d,e)=(b^3-b)/3$.

For $x_j>b$ the positive part of $U_{ji}-C(x_i,x_j)$ counts
the thresholds $t$ such that $x_i<t\le\min(x_j,w_{ji})$.
For $l=n-t+1$ there are $l$ choices of $j$ with $x_j\ge t$.
There are at most $q-l$ choices of $i$ below the threshold
in the top $q$, and at most $l-1$ with $w_{ji}\ge t$ since
$x_j$ is already used. Thus the whole selected sum is at most
\[
 U=q(p-b)(p-b+1)/2+(b^3-b)/3+
                    \sum_{l=1}^{q-1}l\min(q-l,l-1).
\]
The last sum is $3255$.

The selected sum is at least $\sum_{h\ne1}g_h m_h-Y$ by
\eqref{e:pair}. Counting ordered pairs with $g_h\le q$ gives
$\sum_{h\ne1}g_h\ell_h\le npq+2qX$. Thus \eqref{e:average}
and \eqref{e:weighted} imply
\begin{equation}\label{e:small}
 85Y+60X\ \ge\
 L_b=pq(S-a-n)+(pq-105)W_0/n-85U.
\end{equation}
For $0\le b\le16$, $L_b>85\cdot4047$, contradicting
\eqref{e:assume}. For $b=17,18$ we have
$L_b\ge60\cdot4047+25\cdot1200$, so $Y\ge1200$.

\subsection{Counting violations for the remaining ranks}
Assume $17\le b\le43$, let $A$ again be the $b$ old rows with
$x_j<b$, and put
\[
 B_1=1+(S-a+R_*)/85,\quad
 T_+=n-b-B_1,\quad T_-=b-B_1.
\]
Use the weights $\lambda_t^\pm=\min(1,(T_\pm+1-t)_+)$.
For a pair $x_i>b>x_j$ the correction is $U_{ij}+U_{ji}$.
By \eqref{e:pair} and \eqref{e:average}, with $h=ji^{-1}$,
\[
 (U_{ij}-B_1)_++(U_{ji}-B_1)_+
 \le (M_{ij}-B_1)_+
 \le (z_{ij}-1)_++(-\ell_h)_+/85 .
\]
A fixed $h$ occurs at most $b$ times among these oriented
pairs. Write $F_t^+$ for the number of these pairs with
$x_i,w_{ij}$ both in the top $t$ ranks, and $F_t^-$ for the
number with $x_j,w_{ji}$ both in the bottom $t$ ranks.
For $U_{ij}$ the first top cut containing both ranks
has index $n-b+1-U_{ij}$ if $U_{ij}>0$. Summing
$\lambda_t^+$ from that index gives $(U_{ij}-B_1)_+$.
If $U_{ij}=0$, no positive weight can contribute.
The bottom cuts give $(U_{ji}-B_1)_+$ in the same way.
Since $\sum_{h\ne1}(-\ell_h)_+\le Y$, we obtain
\begin{equation}\label{e:budget}
        \sum_{t=1}^n(\lambda_t^+ F_t^+ +\lambda_t^- F_t^-)
                              \le X+bY/85 .
\end{equation}

At each top cut let $V_t$ be the sum of squared deviations of
$c_{u,t}$ from their mean over the $n$ \emph{old} columns.
The new column count is $c_{*,t}=(t+b-N)_+$. On removing this
column and recentering, \eqref{e:variance} gives
\begin{equation}\label{e:V}
 \sum_t V_t\le V+Y,\qquad
 V=\frac{b n(N+2-b)}6-
       \frac Nn\sum_{t=1}^n(c_{*,t}-bt/N)^2 .
\end{equation}

For $\lambda_t^+>0$ we sum $c_{u,t}$ on the $t$ old columns
$s_i$ with $x_i$ in the top $t$ ranks. The new column count
is zero, so the mean over old columns is $bt/n$. For
$\lambda_t^->0$, consider the bottom $t$ ranks instead. The
mean number of rows of $A$ there over old columns is $(b-1)t/n$,
since the new column contains $t$ such rows. In each column
$s_j$ with $x_j$ in the bottom $t$, one such rank belongs to
the new row. The count from the old rows outside $A$ is
$t-1$ minus the count from $A$.
Consequently, with $w_t=t(n-t)/n$,
\begin{align*}
 F_t^+ &\ge bt^2/n-\sqrt{w_t V_t}
                              &&(\lambda_t^+>0),\\
 F_t^- &\ge (n-b+1)t^2/n-t-\sqrt{w_t V_{N-t}}
                              &&(\lambda_t^->0).
\end{align*}
These are Cauchy--Schwarz with the centered indicator of a
$t$-set of old columns. The two lists of cuts are disjoint
since $T_++T_-=n-2B_1$ and $B_1>1$.

Put
\[
\begin{aligned}
 E&=\sum_{t=1}^n\left(\lambda_t^+bt^2/n+
              \lambda_t^-\big((n-b+1)t^2/n-t\big)\right),\\
 W&=\sum_{t=1}^n w_t\big((\lambda_t^+)^2+(\lambda_t^-)^2\big).
\end{aligned}
\]
Another Cauchy--Schwarz inequality, \eqref{e:budget} and
\eqref{e:V} now imply
\begin{equation}\label{e:final}
          E-X-bY/85\le \sqrt{W(V+Y)} .
\end{equation}

\subsection{Final arithmetic}
For $b=17,18$ take $y_0=1200$, and otherwise take $y_0=0$.
We have $Y\ge y_0$. With $c=1-b/85$ put $g(y)=E-4047+cy$.
The following three rational inequalities hold for every
$17\le b\le43$.
\[
    g(y_0)>0,\qquad 2c g(y_0)>W,\qquad g(y_0)^2>W(V+y_0).
\]
The smallest value of $g(y_0)^2-W(V+y_0)$ occurs at $b=19$
and equals $91129804576/628575$.
The quadratic $g(y)^2-W(V+y)$ is therefore positive for
$y\ge y_0$. This contradicts \eqref{e:final} under
\eqref{e:assume}. Hence $X+Y\ge4048$, which gives $I(Q)\ge8800$
by \eqref{e:excess}.

The program \texttt{bounds.py} checks these comparisons over
the rationals. The Lean files check all $44$ cases by kernel
reduction, scaling $E,W,V$ by $85n,85^2n,6nN$ respectively.
This completes the proof of Theorem~\ref{t:group}.

\section{Exact certificates and the remaining gap}\label{s:certificates}

For comparison with the exclusions, we give the positive data
and a finite test of how far four other tables can be repaired.
The positive examples are from earlier work. The repair test
below concerns the specified tables only.

\subsection{Attaining squares}
If $p$ is a permutation of the residues modulo $N$, use the
ordinary representatives $0,\ldots,N-1$ as ranks. Then
\[
 Q(i,c)=p(i+c),\qquad L(i,j)=p^{-1}(j)-i\pmod N
\]
are the position table and its Latin square. Indeed, for
fixed $i$ the two row maps are inverse, and for fixed $c$
the values of $Q(i,c)$ are distinct. For $h\ne0$ write
$D_p(h)=\sum_x|p(x+h)-p(x)|$. With
$S_t=\{x:p(x)<t\}$ one has
\begin{equation}\label{e:prefix}
 D_Q(i,i+h)=D_p(h)=
       2\sum_{t=1}^{N-1}\big(t-|S_t\cap(S_t+h)|\big).
\end{equation}
Each threshold counts the positions separated by its cut.
The two directions across the cut occur equally often.

\begin{proposition}[{\cite{Xia,Trl,RR,AH}}]\label{p:data}
There are attaining squares at all positive orders congruent
to one modulo three through $85$, and at order $97$.
\end{proposition}
\begin{proof}
The numerical certificates in \texttt{Witnesses.lean} are
included in the ancillary files. For each stated $N$, let $w$
be the nonnegative hexadecimal integer in the declaration
\texttt{order}$N$. Set $p(i)=\lfloor w/256^i\rfloor\bmod256$
for $0\le i<N$. The following integer test gives the indicated
counts. It includes zero bytes at either end.
\begin{enumerate}
\item Check that sorting the $N$ values gives $0,\ldots,N-1$.
\item For each $h=1,\ldots,N-1$ sum $|p(x+h)-p(x)|$ over $x$.
The count at $3k(k+1)$ is $2k$ and the count at $3k(k+1)+2$
is $k$ for $k=(N-1)/3$.
\end{enumerate}
There are $30$ permutations, with no tests of nonzero shifts
at $N=1$. For example, the last three give
\[
\begin{array}{c|rr|rr}
 N&a&a+2&\#\{h:D_p(h)=a\}&\#\{h:D_p(h)=a+2\}\\ \hline
 82&2268&2270&54&27\\
 85&2436&2438&56&28\\
 97&3168&3170&64&32
\end{array}
\]
The file \texttt{tables.py} also constructs $L$, recovers the
positions, and compares every row pair with \eqref{e:prefix}.
The equality criterion proves the assertion.
\end{proof}

\subsection{A restriction on repairs}
At $N=109$ the allowed distances are $3996$ and $3998$.
Consider the four permutations in the ancillary directory
\texttt{near109}, in index order starting with \texttt{ranks1.txt}.
Each list gives $p(0),\ldots,p(108)$. They were obtained by
searching the orderings in the quarter-turn construction of
\cite{RR}. We use only the supplied permutations, so the
verification is independent of the search.

\begin{proposition}\label{p:repair}
Each of these squares has $I=17440/3$. For none of them is
there an attaining Latin position table $\widetilde Q$ with
$|\widetilde Q(i,c)-Q(i,c)|\le1$ for every $i,c$.
\end{proposition}
\begin{proof}
For each permutation the counts of nonzero shifts at $3994$,
$3996$ and $3998$ are respectively $4,64,40$, by
\eqref{e:prefix}. Multiplying the absolute deviations by these
counts and then by $109/2$ gives the claimed imbalance. The
first two columns below specify the failing shifts up to sign.
\[
\begin{array}{c|c|r}
 \text{Table}&\{h:1\le h\le54,\ D_p(h)=3994\}
     &\text{Leaves of the certificate}\\ \hline
 1&7,\ 13&170\\
 2&12,\ 40&202\\
 3&21,\ 39&268\\
 4&41,\ 45&307
\end{array}
\]

We first justify testing a common rank permutation even though
$\widetilde Q$ is arbitrary. In each row the change is a product
of disjoint adjacent swaps. Indeed the least moved rank must
exchange with its successor, after which one can remove that
pair and repeat. Fix $t$ and put $x=p^{-1}(t)$,
$y=p^{-1}(t+1)$. In symbol column $c$ the original occurrences
of these two ranks are in rows $x-c,y-c$. Only a swap of
$t,t+1$ can move a rank across the cut at $t+1$. Since the
column count below this cut is unchanged, these two rows must
agree on that swap. As $c$ varies, the nonzero difference
$y-x$ generates $\Z/109\Z$. Thus each swap is used in all
rows or none.

Here are details of the integer certificates for the resulting
systems. Write $z_h=(D_p(h)-3996)/2$ for $1\le h\le54$.
Let $v_{ht}$ be the change in $z_h$ on exchanging the outputs
$t,t+1$ of $p$, $0\le t\le107$. Disjoint swaps change
different cuts in \eqref{e:prefix}, so their contributions add.
Discard variables with $v_{ht}=0$ for every $h$. Setting these
to zero preserves every distance and cannot create a conflict.
For each remaining $t$ write $u_t\in\{0,1\}$ for its swap
indicator. In order of increasing $h$, enter the two inequalities
\[
 \sum_t v_{ht}u_t\le 1-z_h,\qquad
 -\sum_t v_{ht}u_t\le z_h.
\]
Append $u_t+u_{t+1}\le1$ in increasing order of retained $t$,
with absent variables zero.

The files \texttt{proof1.txt} through \texttt{proof4.txt}
encode binary trees in preorder. Row numbers in the inequality
list start at zero. At a line $\mathtt{B}\ t$ append $u_t\le0$
for the first subtree and $-u_t\le-1$ for the second, dropping
the added row on return. This covers both values. At a line
$\mathtt{L}$ the following pairs give row numbers and positive
integer multipliers. For their weighted sum $\sum_t c_tu_t\le r$
verify the strict inequality
\[
                      r<\sum_t\min(0,c_t).
\]
This excludes the entire leaf even for $0\le u_t\le1$.
The ancillary checker recomputes the coefficients by
\eqref{e:prefix} and verifies all $947$ leaves, using all lines
of each file. Thus no allowed repair exists.
\end{proof}

At order $88$ the group-table restriction leaves squares without
such a transversal representation untreated. At order $109$
the last proposition permits no conclusion about larger changes
or a different starting square. Neither the finite tests nor the
asymptotic obstruction settle attainment at every eligible order.

\subsection*{Verification and credits}
The collection \cite{Trl} supplies the permutations through
order $79$, including the order-seven example used here.
The order-$85$ permutation and the quarter-turn construction
are due to retiredrats \cite{RR}. The certificates at $82$
and $97$ are from \cite{AH}, the latter using that construction.
The two-distance test is prior work. In addition to \cite{RR},
the historical notes in \cite{AH} credit ColonistOne with the
test and the degree condition. The proofs here use the cut
method in \cite{AH,T}. Codex assisted with the arguments,
the programs, the formal proofs and the preparation and review
of this manuscript.

The ancillary Lean files verify \eqref{e:excess}, the equality
criterion, Proposition~\ref{p:data}, the sharp upper bound in
Theorem~\ref{t:one} for one omission and the group distance
identities used in Lemma~\ref{l:orbit}. For order $88$ they
check the finite arithmetic and deduce the imbalance bound
for a Latin square assuming the scaled forms of \eqref{e:small}
and \eqref{e:final}. The derivations of these estimates, the
multi-symbol and stability arguments, the finite cut exclusions,
the small-group enumeration and Proposition~\ref{p:repair}
are outside the formal verification.

\end{document}